%% file: paper.tex
\documentclass[10pt,a4paper]{article}
\newcommand{\PaperTitle}{\texorpdfstring{Three-Dimensional Orthogonal Embeddability\\Is \(\exists\mathbb R\)-Complete}{Three-Dimensional Orthogonal Embeddability Is Exists-R-Complete}}
\newcommand{\PaperShortTitle}{Three-Dimensional Orthogonal Embeddability}
\newcommand{\PaperDate}{December 2, 2026}
\newcommand{\PaperAuthor}{Chia Chuan Hsu}
\title{\PaperTitle}
\author{\PaperAuthor}
\date{\PaperDate}
\input{paper-style.tex}
\renewcommand{\paperheading}{%
  \thispagestyle{plain}
  {\color{teal}\rule{\linewidth}{1.1pt}}\par\vspace{3pt}
  {\color{ink}\LARGE\bfseries \PaperTitle\par}
  \vspace{5pt}
  \PaperAuthor\hfill \PaperDate\par
  \vspace{8pt}
}
\newcommand{\ER}{\ensuremath{\exists\mathbb R}}
\newcommand{\R}{\mathbb R}
\begin{document}
\paperheading
\begin{papersummary}
Three-dimensional orthogonal embeddability with distinct projective directions is \ER-complete on connected bipartite graphs without four-cycles. This is the embeddability convention cited by CG-Open16. The incidence graph of a rank-three matroid recovers its point--line incidences and gives the same hardness for faithful embeddings, which also prescribe nonorthogonality on nonedges. A separate guarded reduction from bounded real arithmetic proves weak orthogonality hard on general graphs and yields the literal distinct-coordinate readings with unrestricted lengths. A twin construction gives hardness for distinct unit vectors on connected bipartite graphs. We verify how rank-one projectors encode weak representations in the construction of Dawar and Shah and give a counterexample to its reverse cross-product implication. Lean~4 checks the graph and arithmetic reductions, representation transfers, and both projector counterexamples.
\end{papersummary}

\section{CG-Open16 and the recognition problems}

CG-Open16 in the compendium of Schaefer, Cardinal and Miltzow asks for distinct vectors in \(\R^3\) with orthogonal endpoints on every edge. It leaves nonedges unrestricted and cites the embeddability problem of Arends, Ouaknine and Wampler. Their vector systems identify antipodes and can be viewed as subsets of the real projective plane. Their one-to-one placement therefore requires a distinct direction at each vertex. Theorem~\ref{thm:main} treats this cited convention. The compendium's wording also admits a literal coordinate reading, where two distinct vectors can share a direction and the text leaves the zero vector unspecified. Proposition~\ref{prop:coordinates} covers both unrestricted-length coordinate readings. \cite{compendium,aow}

A direction is a one-dimensional linear subspace of \(\R^3\). Every nonzero vector on it represents the same direction. A \emph{projective embedding} assigns distinct directions to distinct vertices. A \emph{weak representation} uses nonzero vectors with repetitions permitted, or equivalently unit vectors with repetitions permitted. All edge-only formulations require orthogonality on each edge. A \emph{faithful} formulation also requires that every distinct nonadjacent pair have a nonzero dot product.

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.235\linewidth}@{}}
\toprule
\textbf{Edge-only decision} & \textbf{Vector condition} & \textbf{Hardness proved on} \\
\midrule
Projective embedding & Distinct directions, as in the cited embeddability problem & Connected bipartite, no four-cycle \\
Distinct unit vectors & Distinct coordinates, with both signs on a direction permitted & Connected bipartite \\
Weak representation & Nonzero vectors, with repeated directions permitted & General graphs \\
Distinct nonzero vectors & Distinct coordinates and arbitrary positive lengths & General graphs \\
Distinct vectors, zero allowed & Distinct coordinates, including at most one zero & General graphs \\
\bottomrule
\end{tabularx}
\caption{Edge-only restrictions established here for \ER-completeness. All five faithful counterparts are \ER-complete on connected bipartite graphs without a four-cycle by Proposition~\ref{prop:faithful}.}
\label{tab:conventions}
\end{table}

Membership in \ER{} uses three real coordinates per vertex. Unit norms or positive squared norms enforce the specified length convention. Positive squared differences enforce distinct coordinates, and positive squared cross-product norms enforce distinct directions. Each edge has dot product zero. Each faithful nonedge has positive squared dot product. The formula has polynomial size and constant-degree rational polynomials.

\begin{theorem}\label{thm:main}
Three-dimensional projective embeddability is \ER-complete, even on connected bipartite graphs without a four-cycle. The same graph class gives \ER-completeness for faithful projective embeddability.
\end{theorem}

\section{From matroid lines to an incidence graph}

Kim, de Mesmay and Miltzow prove \ER-hardness for rank-three matroid representability. Their direct construction in Section~6 uses distinct projective points, with the stipulated dependencies arising from collinearities of triples. In particular the produced matroids are simple, so every singleton and every pair of distinct elements is independent. We use these hard instances with an explicit list of bases. Rank three allows that list to be written by enumerating the independent triples. \cite[Section 6]{matroid}

The elements of a simple rank-three matroid form a set \(P\) of points. For distinct \(p,q\in P\) put
\[
 L_{pq}=\{p,q\}\cup\{r\in P\setminus\{p,q\}:\{p,q,r\}\text{ is dependent}\}.
\]
These are the rank-two flats. Deduplicate these sets to get a line set \(\mathcal L\). Every pair of points belongs to a unique line. Define \(G_M\) with vertex parts \(P,\mathcal L\) and an edge \(pL\) exactly when \(p\in L\). Every line has at least two points and two different lines have at most one point in common. Thus \(G_M\) is connected and has no four-cycle. The line set is computable in polynomial time. Its size is at most \(\binom{|P|}{2}\), and the number of edges is at most \(2\binom{|P|}{2}\) since \(|L|\le 2\binom{|L|}{2}\) and each point pair contributes to exactly one of the latter terms. Dobler et al.\ use the same rank-two flat sets in a reduction to hypergraph line representations. \cite{hypergraphs}

\subsection{Recovering a matroid from a graph embedding}

In an orthogonal embedding of \(G_M\), read a point vertex as a point ray and a line vertex as the normal to a projective line. An edge gives incidence. Suppose \(p\notin L\) in the matroid and \(p\) nevertheless lies on the geometric line for \(L\). Choose any \(q\in L\). The line vertex \(L_{pq}\) is distinct from \(L\). Their two line normals would both be orthogonal to the distinct point rays \(p,q\). The orthogonal complement of the span of those two points is one-dimensional, so the normals would represent the same ray. Injectivity rules this out.

Consequently every point--line incidence is exact. Since the geometric line through distinct point rays \(p,q\) is the one for \(L_{pq}\), the matroid triples are precisely the collinear triples. The points are nonzero and pairwise nonparallel, so this recovers independence on every subset of size at most three and therefore represents the matroid.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,point/.style={circle,draw=teal,fill=softteal,minimum size=8mm},
  line/.style={rounded corners=2pt,draw=ink,minimum width=13mm,minimum height=8mm}]
\node[point] (p) at (0,0) {\(p\)};
\node[point] (q) at (3.2,0) {\(q\)};
\node[line] (m) at (0,-1.3) {\(L_{pq}\)};
\node[line] (l) at (3.2,-1.3) {\(L\)};
\draw[black] (p)--(m) (m)--(q) (q)--(l);
\draw[dashed,rust] (p)--(l);
\node[align=left,anchor=west] at (3.9,-0.65) {The dashed incidence would give two\\different lines through the same two points.};
\end{tikzpicture}
\caption{Injectivity rules out an unintended incidence even though the graph only prescribes orthogonality on edges.}
\end{figure}

\subsection{Producing a faithful graph embedding}

Start with a real representation of the simplified matroid. Use its point vectors \(p\) and, for each rank-two flat, take a nonzero normal \(n\) to its plane through the origin. Each family is injective on rays and the point--line dot products encode exactly the required incidences. It remains to separate the two families on rays and to prevent orthogonal pairs within either family.

Choose nonzero perpendicular vectors \(u,v\) so that \(v^\top p\ne0\) for every point and \(u^\top n\ne0\) for every normal. For example, use \(u=(1,t,t^2)\) and \(v=(-t-t^4,1,t^2)\). These vectors are perpendicular for every real \(t\). Each constraint on \(t\) excludes the roots of a nonzero polynomial since the point or normal vector is nonzero. There are finitely many such polynomials.

For a real parameter \(s\), send points and normals to
\[
 p'=p+s(v^\top p)u,\qquad
 n'=n-s(u^\top n)v .
\]
The two maps are \(T_s=I+suv^\top\) and \(T_s^{-\top}=I-svu^\top\), since \(u^\top v=0\). Thus \(p'^\top n'=p^\top n\) and each map preserves distinct rays within its family. For a point--normal pair, consider
\[
 (u^\top p')(v^\top n')-(v^\top p')(u^\top n').
\]
Its coefficient of \(s^2\) is \(- (v^\top p)(u^\top n)\|u\|^2\|v\|^2\), which is nonzero. Choose \(s\) away from its finitely many zeros for every cross pair. This separates all point rays from all normals. For two point vectors the leading coefficient of their translated dot product is \((v^\top p_i)(v^\top p_j)\|u\|^2\); for two normals it is \((u^\top n_i)(u^\top n_j)\|v\|^2\). These coefficients are nonzero too. Avoiding those finitely many zeros makes the representation faithful. This completes the reduction and the proof of Theorem~\ref{thm:main}.

\section{Weak orthogonality from bounded real arithmetic}
\label{sec:weak}
\input{weak-orthogonality.tex}

This is the graph theorem used in the grounded-star reduction of the conductance companion manuscript. The companion adds a pinned port and translates an orthogonality representation in three dimensions into an affine realization of order four. The weak hardness construction uses triangles. On any bipartite graph, assigning one coordinate axis to each part gives a weak representation. Rescaling gives distinct nonzero vectors of unrestricted length on the same graph. \cite{sparse}

\section{Transferring between coordinate conventions}
\label{sec:conventions}

\begin{proposition}[Distinct coordinates and unrestricted lengths]\label{prop:coordinates}
Requiring distinct nonzero coordinate vectors of unrestricted length gives a decision equivalent to weak orthogonality on the same graph. If zero is allowed, weak orthogonality on \(G\) is equivalent to distinct-coordinate embeddability on the disjoint union of two copies of \(G\). Both coordinate decisions are \ER-complete.
\end{proposition}
\begin{proof}
Normalize a weak representation, enumerate the vertices, and give the normalized vector at vertex \(i\) length \(i+1\). This makes all coordinates distinct, with every edge still orthogonal. Conversely, a distinct nonzero assignment is a weak representation after normalizing. If zero is permitted, at most one vertex can receive zero. In a solution on the two copies of \(G\), one copy consequently gives a weak representation with all vectors nonzero. A weak representation supplies a nonzero assignment on both copies, and rescaling the entire union gives distinct coordinates. The constructions and the membership formula are polynomial, so Proposition~\ref{prop:orthogonal-hard} supplies hardness.
\end{proof}

\begin{proposition}[Distinct unit vectors with antipodes allowed]\label{prop:units}
Let \(G^{(2)}\) have two nonadjacent copies of each vertex of \(G\), with all four edges between the two pairs corresponding to an original edge. Then \(G\) has a projective embedding if and only if \(G^{(2)}\) has an embedding by distinct unit coordinate vectors. This gives \ER-completeness for distinct unit vectors even on connected bipartite graphs.
\end{proposition}
\begin{proof}
A projective embedding supplies the two opposite unit vectors on each direction. Orthogonality is unchanged by flipping signs. Conversely, suppose that all assigned unit vectors of \(G^{(2)}\) are distinct. A direction contains at most two of them. Any set of \(k\) vertices of \(G\) therefore has at least \(k\) directions among its \(2k\) copies. Hall's marriage theorem selects one distinct direction for each original vertex from its two copies. Each original edge remains orthogonal because all four edges were required. This takes a graph with \(n\) vertices and \(m\) edges to one with \(2n\) vertices and \(4m\) edges. The construction preserves bipartiteness and connectivity on the hard inputs, which are connected and have at least one edge. Each original edge gives a four-cycle in the resulting graph. Apply Theorem~\ref{thm:main}.
\end{proof}

The four-cycle separates projective from unit-coordinate embeddability. Its two sides can use \(e_1,-e_1\) and \(e_2,-e_2\). If each vertex instead needs its own direction, two opposite vertices leave only a single direction perpendicular to both for the other pair. The complete bipartite graph \(K_{3,3}\) separates the unit-coordinate and weak versions. Three distinct unit vectors on one side need at least two directions. The two sides would then span perpendicular subspaces of dimension at least two each, which is impossible in dimension three. A four-clique separates the two unrestricted-length coordinate readings. It can use \(0,e_1,e_2,e_3\), while four nonzero pairwise orthogonal vectors would be linearly independent. \cite[Section 2]{aow}

\begin{proposition}[Faithful versions]\label{prop:faithful}
All five faithful decisions in Table~\ref{tab:conventions} are \ER-complete on connected bipartite graphs without a four-cycle.
\end{proposition}
\begin{proof}
Use the same graphs \(G_M\) as in Theorem~\ref{thm:main}. Every line has at least two points. Every point is on at least two lines since there is a point outside any particular line in a rank-three matroid. Each part has at least two vertices, so every vertex has a distinct nonneighbor. Consequently a faithful assignment gives no vertex the zero vector, which would be orthogonal to its nonneighbor.

Any two nonzero vectors sharing a direction are nonorthogonal to each other and have the same orthogonality relation to every other vector. In a faithful assignment, the corresponding vertices must have identical neighborhoods. Vertices on opposite sides cannot have identical neighborhoods because their neighborhoods are nonempty and lie in disjoint parts. Vertices on the same side with identical neighborhoods share two neighbors, giving a four-cycle. Thus any faithful assignment is projective on these inputs. In the other direction, normalizing the faithful projective construction supplies unit vectors that already have distinct coordinates. This satisfies each faithful convention and completes the reduction.
\end{proof}

\section{Relation to prior work}

The weak edge-only problem is the usual orthogonality-dimension decision in dimension three. Normalization gives unit vectors, with repetitions allowed. Peeters and Eisenberg-Nagy, Laurent and Varvitsiotis establish NP-hardness, and Haviv and Rabinovich study kernelization for orthogonality dimension. The direct proof in Section~\ref{sec:weak} uses bounded real arithmetic and guards for the required noncoincidences. For projective embeddings we use rank-three matroid hardness and point--line incidences to obtain the connected, bipartite, four-cycle-free restriction. Siddique and Mian formalize certificates for individual nonembeddability instances. \cite{peeters,completion,haviv,matroid,hypergraphs,siddique}

\subsection{What the projector reduction implies}
\label{sec:projectors}

Dawar and Shah's Definition~5.2 assigns orthogonal projectors to vertices. For each edge \(uv\) it requires \(P_uP_v=0\), and on each maximum-cardinality clique it requires \(\sum_v P_v=I\). The assignment may use projectors of any rank, including zero. Their Proposition~6.7 constructs \(\mathsf{CKE}(G_t)\) from a projective cross-product term \(t\). We use the construction as printed in the LICS paper and the proof in its arXiv version. \cite[Definition~5.2 and Section~6.1]{dawar}

\begin{proposition}[Rank-one assignments on the product construction]
\label{prop:cke}
For every nonempty finite simple graph \(G\), the clique number of \(\mathsf{CKE}(G)\) is three. Weak representability of \(G\) is equivalent to weak representability of \(\mathsf{CKE}(G)\), and hence to a rank-one orthogonal assignment on \(\mathsf{CKE}(G)\) in the sense of Definition~5.2.
\end{proposition}
\begin{proof}
A clique in the categorical product \(G\times G_{\mathsf{CK}}\) projects injectively to a clique of \(G_{\mathsf{CK}}\). Distinct vertices in a clique must have adjacent second coordinates, since \(G_{\mathsf{CK}}\) has no loops. This factor is the orthogonality graph of nonzero directions in \(\R^3\), so its clique number is at most three. Each added consistency gadget consists of two triangles sharing an edge. Its two fresh vertices are adjacent to each other and to the two terminals, which lie over the same vertex of \(G\) and are nonadjacent. Every clique meeting a fresh vertex is thus contained in that gadget and has size at most three. There is at least one gadget and hence a triangle, since \(G\) is nonempty and the factor has at least two vertices.

Given a weak representation of \(G\), give each product vertex the vector at its first coordinate. In each gadget fill the two fresh vertices with an orthonormal basis of the plane perpendicular to the common terminal vector. This is the rank-one extension used in the forward direction of Proposition~6.7 after triangle completion. Conversely, in a weak representation of \(\mathsf{CKE}(G)\) the two terminal vectors of every gadget are perpendicular to the same pair of orthogonal nonzero vectors. They therefore share a direction. This gives one direction over each vertex of \(G\), and each original edge imposes orthogonality by pairing it with any edge in the factor.

For a nonzero vector \(z_v\), set \(P_v=z_vz_v^\top/(z_v^\top z_v)\). Edge orthogonality gives \(P_uP_v=0\). The three directions on every maximum clique of \(\mathsf{CKE}(G)\) form an orthogonal basis of \(\R^3\), so the three projectors sum to \(I\). Conversely, select a nonzero vector in the image of each rank-one projector. The edge equations give orthogonality of those vectors.
\end{proof}

\paragraph{A counterexample to the reverse term implication.}
Take the term
\[
 t=(x_1\times x_2)\times(x_2\times x_1).
\]
Whenever the inner projective cross products are defined, they are the same direction, since the two Euclidean cross products differ by a sign. The outer cross product is therefore undefined on every input. After the root is identified with \(x_1\), the parse graph \(G'_t\) is a four-cycle with parts \(\{x_1,x_2\}\) and \(\{x_1\times x_2,x_2\times x_1\}\). Assign \(e_1,e_2\) to \(x_1,x_2\) and assign \(e_3\) to both inner-term vertices. Each edge of \(G'_t\) is orthogonal. Complete each edge to a triangle by giving its fresh vertex the remaining coordinate axis, obtaining a weak representation of \(G_t\). Proposition~\ref{prop:cke} supplies even a rank-one assignment of \(\mathsf{CKE}(G_t)\). The implication from item~(2) to item~(1) of Dawar and Shah's Proposition~6.7 thus fails for the stated construction. A common perpendicular to the two operands can represent a cross-product direction only when the operands have distinct directions.

\paragraph{The unrestricted-rank step.}
Under Definition~5.2, the implication in Lemma~6.6 also has a counterexample. Let \(G\) be the wheel formed from a five-cycle and a hub. Every maximal clique is a triangle. Give each product vertex over the hub the projector \(I\), and each over a rim vertex the projector \(0\). For a gadget with common terminal projector \(P\), assign \(I-P\) and \(0\) to the fresh vertices. The product edges are orthogonal, every product triangle projects to a hub triangle, and both triangles in each gadget sum to \(I\). These projectors satisfy Definition~5.2 on \(\mathsf{CKE}(G)\). A rank-one assignment on \(G\) would put all rim vectors in the two-dimensional plane perpendicular to the hub direction. Orthogonality then alternates between two perpendicular directions around an odd cycle, which is impossible.

The projector comparison therefore gives a valid equivalence at rank one on the constructed graph. The general-graph hardness in this paper follows from Proposition~\ref{prop:orthogonal-hard}, which supplies the noncoincidence and finite-coordinate conditions through the guarded arithmetic construction.

\section{Formal verification}
\label{sec:formal}

The definitions in \file{MatroidOrthogonality.lean} generate the rank-two flats and incidences from a rank-three basis table. Lean checks connectedness, bipartiteness, absence of four-cycles, quadratic size bounds, and the equivalences between matroid representability and projective or faithful embeddability. It also proves \file{faithful\_assignment\_is\_embedding}, which recovers distinct nonzero directions from exact edge and nonedge relations on these inputs. \file{OrthogonalEmbeddability.lean} verifies the incidence recovery and the faithful coordinate change. \file{HardnessFeasibility.lean} checks the unit-norm and projective polynomial formulations.

\file{SparseEditHardness.lean} implements the bounded-arithmetic graph construction, verifies its vertex and edge-record bounds, and proves its equivalence to ETR-INV. Its dependencies check the guards, coordinate chart, arithmetic and range constraints. \file{OrthogonalConventions.lean} verifies the two unrestricted-length transfers and the distinct-unit-vector twin equivalence. The manuscript gives the complexity-class conclusions from published source hardness and the bit-complexity argument.

\file{DawarShahCounterexamples.lean} formalizes the two counterexamples in Section~\ref{sec:projectors}. It checks the partial projective cross product, the parse graph and its triangle completion, the categorical product and consistency gadgets, and the matrix projector conditions on all edges and maximum cliques. Lean proves that the term is undefined for every input and that the output has an assignment of projectors of matrix rank one. For the five-cycle wheel it checks the maximal-clique condition, gives the unrestricted assignment on its \(\mathsf{CKE}\) output, and proves that the wheel has no rank-one assignment. Both theorems quantify over any finite simple factor graph with at least two vertices, including the CK factor.

\begin{verbatim}
lake build DawarShahCounterexamples OrthogonalEmbeddability \
  MatroidOrthogonality SparseEditHardness HardnessFeasibility \
  OrthogonalConventions
\end{verbatim}
The repository's \file{ProofAudit.lean} checks axiom dependencies after a full build. \artifact{orthogonal-embeddability}.

\section*{AI use disclosure}
GPT-6.2 Sol contributed to the earlier proofs, Lean development and manuscript preparation. OpenAI Codex assisted this revision by checking the cited constructions, deriving and formalizing the counterexamples, revising the exposition, and running the proof audit. GPT-6.2 Astra independently checked the statements against the cited construction and reran Lean and the axiom audit.

\end{document}

%% file: paper-style.tex
\usepackage[a4paper,margin=23mm,top=22mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172D3A}
\definecolor{teal}{HTML}{126778}
\definecolor{rust}{HTML}{9B4223}
\definecolor{softteal}{HTML}{E3F2F2}
\definecolor{softrust}{HTML}{FAE9E2}
\definecolor{faint}{HTML}{ECF0F2}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={\PaperTitle},pdfauthor={\PaperAuthor}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\providecommand{\PaperDate}{November 29, 2026}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\artifact}[1]{\href{https://github.com/easyvibecoding/math/tree/0180bd0455db40334076edf4126dd5e961269d6d/research/#1}{Research artifacts and reproduction commands}}
\newcommand{\paperheading}{%
  \thispagestyle{plain}
  {\color{teal}\rule{\linewidth}{1.1pt}}\par\vspace{3pt}
  {\color{ink}\LARGE\bfseries \PaperTitle\par}
  \vspace{5pt}
  \PaperAuthor
  \hfill \PaperDate\par
  \vspace{8pt}
}
\newenvironment{papersummary}{\small\noindent\textbf{Abstract}\par}{\par\vspace{4pt}}

%% file: weak-orthogonality.tex
A weak representation assigns a unit vector in \(\mathbb R^3\) to each vertex and makes the endpoints of each edge orthogonal. Vertices may share a direction when the constraints permit it. Its rank-three zero-edge Gram completion form was already known to be NP-hard. \cite[Theorem 3.1]{completion}

\begin{proposition}[A fixed graph excluding coincident rays]\label{prop:guard}
For \(k\ge 0\), construct \(H_k(a,b)\) on two terminals as follows. Take \(H_0(a,b)\) to be the edge \(ab\). For \(k>0\), add two private triangles \((s_i,t_i,N_i)\) for \(i=1,2\), the edges \(as_i,bt_i\), and \(H_{k-1}(N_1,N_2)\). Its terminals have distinct rays in every real three-dimensional orthogonal representation. Any two unit vectors whose absolute inner product is at most \(k/(k+2)\) extend to a representation of \(H_k\).
\end{proposition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
  vertex/.style={circle,draw=teal,fill=softteal,minimum size=7mm,inner sep=0pt}]
\node[vertex,draw=rust,fill=softrust] (a) at (0,1) {\(a\)};
\node[vertex,draw=rust,fill=softrust] (b) at (0,-1) {\(b\)};
\node[vertex] (s1) at (2,1) {\(s_1\)};
\node[vertex] (t1) at (2,-1) {\(t_1\)};
\node[vertex] (n1) at (3.45,0) {\(N_1\)};
\node[vertex] (n2) at (5.80,0) {\(N_2\)};
\node[vertex] (s2) at (7.25,1) {\(s_2\)};
\node[vertex] (t2) at (7.25,-1) {\(t_2\)};
\draw[teal] (s1)--(t1)--(n1)--(s1) (s2)--(t2)--(n2)--(s2) (a)--(s1) (b)--(t1);
\draw[teal] (a) to[out=70,in=110,looseness=.5] (s2) (b) to[out=-70,in=-110,looseness=.5] (t2);
\draw[dashed,rust] (n1)--node[above,align=center] {\(H_{k-1}\)} (n2);
\end{tikzpicture}
\caption{The recursion for \(H_k\). The dashed connector denotes the entire inner graph, with \(N_1,N_2\) as its terminals.}
\end{figure}

\begin{proof}
This is the nested Clifton construction of Ramanathan et al. We include the real-coordinate argument to make its applicability to edge-only constraints explicit. The edge \(H_0\) has both properties. If the terminal rays of \(H_k\) coincide, each orthogonal pair \((s_i,t_i)\) spans their common orthogonal plane, so both \(N_i\) have the terminal ray. The induction hypothesis on the inner graph excludes that case. \cite[Theorem 4]{clifton}

Change the sign of \(b\) if necessary and write \(r=a^\top b\ge0\). Set
\[
 d=\frac1{k+1},\qquad A=a+b,\qquad B=a-b,\qquad C=a\times b .
\]
The vectors \(A,B,C\) are mutually perpendicular. For \(k>0\), \(r<1\) and the denominators below are positive. Since \(r\le k/(k+2)\), we have \((1+r)d\le1-r\). Take the nonnegative square roots
\[
 x^2=\frac{1+r-(1-r)d}{4(1+r)},\qquad
 y^2=\frac{1-r-(1+r)d}{4(1-r)},\qquad
 z^2=\frac{d}{(1+r)(1-r)}.
\]
Direct substitution gives two unit vectors \(N_\pm=xA+yB\pm zC\) with \(N_+^\top N_-=(k-1)/(k+1)\). For either normal \(N\), we have \((a^\top N)(b^\top N)=r\). Thus the projections of \(a,b\) onto \(N^\perp\) are perpendicular. When both projections are nonzero, take their normalized directions in reverse order for \(s_i,t_i\). When one projection vanishes, use the other projection for the triangle vertex unconstrained by it, and its perpendicular direction for the remaining vertex. If both vanish, any orthonormal pair in \(N^\perp\) works. The induction hypothesis supplies \(H_{k-1}(N_+,N_-)\). Changing any terminal sign preserves all orthogonality constraints.
\end{proof}

\begin{proposition}[Direct reduction from bounded arithmetic]\label{prop:orthogonal-hard}
Deciding whether a graph admits a real three-dimensional unit orthogonality representation is \(\exists\mathbb R\)-complete.
\end{proposition}
\begin{proof}
Membership is the feasibility of unit-norm and edge-orthogonality quadratic equations. For hardness, start with ETR-INV, which uses \(x=1\), \(x+y=z\) and \(xy=1\) with all input variables in \([1/2,2]\). Variables may repeat within a constraint. That restricted problem is \(\exists\mathbb R\)-complete. \cite[Definition 5 and Theorem 7]{etrinv}

We use projective incidence in \(\mathbb{RP}^2\). A point is a ray and a line is specified by a normal ray. Their incidence is orthogonality, so a join of two points uses a fresh line vertex adjacent to each point and a meet of two lines uses a fresh point vertex adjacent to each normal. The relevant joins and meets will always have unique rays. This form of arithmetic incidence is related to Kapovich and Millson's metric-graph construction. Their analysis also illustrates why points at infinity require care for a decision problem. \cite[Sections 12--13 and Remark 12.8]{kapovich}

Begin with a triangle on \(O,X_\infty,Y_\infty\). The normals to the \(x\)-axis, \(y\)-axis and line at infinity are \(Y_\infty,X_\infty,O\), respectively. Put \(I\) on the \(x\)-axis by adding \(IY_\infty\) and put \(J\) on the \(y\)-axis by adding \(JX_\infty\). Attach a private \(H_{20}\) from \(I\) to each endpoint of its axis and from \(J\) to each endpoint of its axis. The terminal property excludes the axis endpoints. In a graph witness, first send the orthogonal triangle to the coordinate axes by an orthogonal change of basis. A diagonal projective map then gives \(O=(0,0,1)\), \(X_\infty=(1,0,0)\), \(Y_\infty=(0,1,0)\), \(I=(1,0,1)\), and \(J=(0,1,1)\) as projective points. Apply the inverse transpose to the normals of the incidence construction. The shared coordinate-axis labels retain their rays under both diagonal maps. Each guard gives a noncoincidence in the original witness, and that condition survives the projective change on its point terminals. In the forward construction we can choose the displayed coordinates from the start. The four frame guards then extend since their endpoint overlaps in absolute value are \(1/\sqrt 2\).

Represent a number \(x\) by its point \(X=(x,0)\) on the affine \(x\)-axis. Attach \(H_{20}\) from each input or auxiliary number to \(X_\infty\). This ensures its affine coordinate exists in any representation, since the axis has exactly one point at infinity. For a forward witness with \(|x|\le 2\) the absolute overlap is \(|x|/\sqrt{1+x^2}\le2/\sqrt 5<20/22\), so all these private guards can be filled independently.

For an addition \(x+y=z\), let \(D_y\) be the intersection of \(JY\) with the line at infinity. In homogeneous coordinates it is \((y,-1,0)\). Intersect the vertical through \(X\) and horizontal through \(J\) to get \((x,1)\). The line through this point in direction \(D_y\) meets the \(x\)-axis at \((x+y,0)\), which is the required output vertex \(Z\). For a multiplication \(xy=z\), the line through \(X\) with the direction of \(IJ\) meets the \(y\)-axis at \((0,x)\). The line through \((0,x)\) in direction \(D_y\) meets the \(x\)-axis at \((xy,0)\). These intersections are unique for all finite inputs. The line \(JY\) always contains two distinct finite points, its direction always has nonzero vertical coordinate, and the direction of \(IJ\) has nonzero horizontal coordinate. The constructions therefore also work with zero values and shared input or output vertices.

Enforce \(x=1\) by requiring \(X\) to lie on the line joining \(I\) and \(Y_\infty\). For \(xy=1\) use the multiplication with output \(I\). Compute \(2\) by \(1+1\), and fix \(1/2\) by \(1/2+1/2=1\). Enforce the range of each original variable by guarded real auxiliaries \(s,t\) satisfying \(x=1/2+s^2\) and \(2=x+t^2\). These identities give both inequalities in every graph witness, with \(s,t\) read as finite real coordinates. A solution of ETR-INV supplies \(s,t\) of magnitude at most \(\sqrt{3/2}\), and the numbers used in the range checks have magnitude at most \(2\). The finite incidence construction and Proposition~\ref{prop:guard} extend it to a graph witness. Conversely, reading all the finite scalar points produces a feasible input assignment.

Each arithmetic constraint and bound uses a fixed number of incidence vertices and guards. \(H_{20}\) contributes 120 private vertices and 201 edges. The executable Lean construction reserves seven private slots per atom, including any unused slots. With \(n\) input variables and \(m\) clauses, it produces \(741+633n+7m\) vertices and at most \(1243+1070n+15m\) edge records. Each endpoint index takes logarithmically many bits in the output size. Building the lists therefore takes polynomial time in the explicit input length.
\end{proof}